\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The mixed moments of the inversion number and the major index on words are polynomials}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\QQ}{\mathbb Q}

\newcommand{\EE}{\mathbb E}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\maj}{\operatorname{maj}}
\newcommand{\FM}{\mathit{FM}}
\newcommand{\ff}[2]{#1^{\underline{#2}}}
\newcommand{\ee}{\mathbf e}
\newcommand{\file}[1]{\texttt{#1}}

\title[Mixed moments of inv and maj on words]{The mixed moments of the inversion number and the major index on words are polynomials}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Take a random word in which the letter $k$ occurs exactly $a_k$ times, $k=1,\dots,d$. Thiel proved in 2016 that its inversion
number and its major index are asymptotically jointly normal. The proof shows that their mixed factorial moments, for words with a
given last letter, are rational functions of $a_1,\dots,a_d$, and Thiel reported that computer experiments suggest that they are
polynomials. We prove this. The moment of order $(r,s)$ is a polynomial of degree at most $3(r+s)/2$, and this bound is attained if
$r+s$ is even and $d\ge2$. The proof is an induction on $r+s$ with the recurrence that comes from deleting the last letter. We use the
same center for all words, whatever their last letter is. Then the part of the recurrence with the lower moments vanishes on the hyperplane
$a_1+\dots+a_d=0$ and can be divided by $a_1+\dots+a_d$. What remains is to invert a linear operator on polynomials that is triangular
with respect to the degree. The terms of highest degree are moments of a normal distribution, which gives another proof of Thiel's
theorem. Without a condition on the last letter, the moments for all $d$ are given by one quasisymmetric function. For example, the covariance of the
two statistics is $\frac1{12}\sum_{j<k}a_ja_k(a_k-a_j+3)$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Words}

The \emph{inversion number} and the \emph{major index} of a word $w=w_1w_2\cdots w_N$ with letters in $\{1,\dots,d\}$ are
\[
  \inv(w)=\bigl|\{(x,y):1\le x<y\le N,\ w_x>w_y\}\bigr|\qquad\text{and}\qquad\maj(w)=\sum_{x<N,\;w_x>w_{x+1}}x .
\]
For a vector $a=(a_1,\dots,a_d)$ of nonnegative integers let $S(a)$ be the set of the words in which every letter $k$ occurs exactly
$a_k$ times. Their length is $N=a_1+\dots+a_d$. If $a_i\ge1$, let $S(a,i)$ be the set of the words in $S(a)$ whose last letter is $i$.
We take a word at random from one of these sets, and all its words have the same probability. Table~\ref{tab:words} shows an example.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccc}
\toprule
 & \multicolumn{3}{c}{last letter $1$} & \multicolumn{3}{c}{last letter $2$}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
$w$ & $1221$ & $2121$ & $2211$ & $1122$ & $1212$ & $2112$\\
\midrule
$\inv(w)$ & $2$ & $3$ & $4$ & $0$ & $1$ & $2$\\
$\maj(w)$ & $3$ & $4$ & $2$ & $0$ & $2$ & $1$\\
\bottomrule
\end{tabular}
\caption{The six words with two letters $1$ and two letters $2$.}
\label{tab:words}
\end{table}

The two statistics have the same distribution on $S(a)$, as MacMahon \cite{MacMahon} proved, and by a theorem of Foata \cite{Foata} also on
every set $S(a,i)$. Their mean on $S(a)$ and their mean on $S(a,i)$ are
\begin{equation}\label{eq:means}
  \mu(a)=\frac12\sum_{j<k}a_ja_k\qquad\text{and}\qquad\mu_i(a)=\mu(a-\ee_i)+\sum_{k>i}a_k,
\end{equation}
where $\ee_i$ is the $i$-th unit vector: the last letter $i$ forms an inversion with every greater letter. In Table~\ref{tab:words} these
means are $\mu=2$, $\mu_1=3$ and $\mu_2=1$.

\subsection{The question}

For permutations, that is, for $a=(1,\dots,1)$, Baxter and Zeilberger \cite{BZ} proved that $\inv$ and $\maj$ are asymptotically
independent and jointly normal. Thiel \cite{Thiel} found the limit for words. If $a=tm$ with a fixed vector $m$ and $t\to\infty$, then the
two statistics, after the usual normalization, converge to a pair of normal variables whose correlation is in general not $0$. Both proofs
study the mixed factorial moments
\begin{equation}\label{eq:FM}
  \FM(a,i,r,s)=\EE\Bigl(\ff{(\inv-\mu_i(a))}{r}\,\ff{(\maj-\mu_i(a))}{s}\Bigr)
\end{equation}
of a random word in $S(a,i)$, where $\ff xr=x(x-1)\cdots(x-r+1)$. From Table~\ref{tab:words} we find $\FM((2,2),1,1,1)=-1/3$ and
$\FM((2,2),2,1,1)=1/3$.

For permutations of $n$ letters these moments are polynomials in $n$ and $i$ \cite{BZ}. If $r=0$ or $s=0$, then they are polynomials in
$a_1,\dots,a_d$ because of the product formula for the generating function of one statistic, see \cite{CJZ}. In general Thiel proved that
$\FM(a,i,r,s)$ is a rational function of $a_1,\dots,a_d$ with the denominator $(N-1)(N-2)\cdots(N-4(r+s))$ \cite[Lemma 1]{Thiel}. After
this lemma we read that
\begin{quote}
computational experiments suggest that the $\FM(a,i,r,s)$ are even polynomials in $a_1,\dots,a_d$,
\end{quote}
and that Thiel was unable to prove this. We have not found a proof in the literature.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $d\ge1$, $1\le i\le d$ and $r,s\ge0$.
\begin{enumerate}
\item[(a)] There is a polynomial in $\QQ[a_1,\dots,a_d]$ of degree at most $3(r+s)/2$ whose value is $\FM(a,i,r,s)$ for all vectors $a$ of
nonnegative integers with $a_i\ge1$.
\item[(b)] There is a polynomial in $\QQ[a_1,\dots,a_d]$ of degree at most $3(r+s)/2$ whose value, for all vectors $a$ of nonnegative
integers, is the mean of $\ff{(\inv-\mu(a))}{r}\,\ff{(\maj-\mu(a))}{s}$ on $S(a)$.
\end{enumerate}
Both statements remain true if the falling factorials are replaced by the powers $(\inv-\mu_i(a))^r(\maj-\mu_i(a))^s$ and
$(\inv-\mu(a))^r(\maj-\mu(a))^s$. If $r+s$ is even and $d\ge2$, then all these polynomials have the degree $3(r+s)/2$.
\end{theorem}

The polynomials in (b) for different numbers $d$ of letters belong together.

\begin{proposition}\label{prop:quasi}
For all $r,s\ge0$ there are rational numbers $c_\alpha$, one for every finite sequence $\alpha=(\alpha_1,\dots,\alpha_l)$ of positive
integers with $\alpha_1+\dots+\alpha_l\le3(r+s)/2$, such that for all $d$ and all $a=(a_1,\dots,a_d)$ the mean on $S(a)$ is
\begin{equation}\label{eq:quasi}
  \EE\bigl((\inv-\mu(a))^r(\maj-\mu(a))^s\bigr)=\sum_\alpha c_\alpha\sum_{1\le k_1<\dots<k_l\le d}a_{k_1}^{\alpha_1}a_{k_2}^{\alpha_2}\cdots
  a_{k_l}^{\alpha_l}.
\end{equation}
\end{proposition}

The inner sums are the monomial quasisymmetric functions of Gessel \cite{Gessel}. Two examples are
\begin{equation}\label{eq:cov}
\begin{aligned}
  \EE\bigl((\inv-\mu(a))(\maj-\mu(a))\bigr)&=\frac1{12}\sum_{j<k}a_ja_k(a_k-a_j+3),\\
  \EE\bigl((\inv-\mu(a))(\maj-\mu(a))^2\bigr)&=-\frac16\sum_{j<k}a_j(a_j-1)a_k .
\end{aligned}
\end{equation}
For permutations of $n$ letters every inner sum in \eqref{eq:quasi} is a binomial coefficient $\binom nl$ with $l\le3(r+s)/2$. So the
moments are polynomials in $n$ of degree at most $3(r+s)/2$, in agreement with \cite{BZ}, and the first formula in \eqref{eq:cov} becomes
the covariance $n(n-1)/8$ that is given there.

Table~\ref{tab:two} shows all moments with $2\le r+s\le4$ for words with two letters. The entry for $(2,0)$ is the variance of the
statistic of Mann and Whitney \cite{MW}. For words with a given last letter we get for instance
\begin{equation}\label{eq:last}
  \FM((a,b),1,1,1)=\tfrac1{12}(a-1)b(b-a-2),\qquad\FM((a,b),2,1,1)=\tfrac1{12}a(b-1)(b-a+2).
\end{equation}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{cl}
\toprule
$(r,s)$ & mean of $(\inv-\mu)^r(\maj-\mu)^s$\\
\midrule
$(2,0)$, $(0,2)$ & $\frac1{12}ab(a+b+1)$\\
$(1,1)$ & $\frac1{12}ab(b-a+3)$\\
\midrule
$(3,0)$, $(0,3)$ & $0$\\
$(2,1)$ & $-\frac1{12}ab(a-1)(b+1)$\\
$(1,2)$ & $-\frac16ab(a-1)$\\
\midrule
$(4,0)$, $(0,4)$ & $\frac1{240}ab(a+b+1)\bigl(5ab(a+b)-2(a^2+b^2)+3ab-2(a+b)\bigr)$\\
$(3,1)$ & $\frac1{240}ab\bigl(5ab^3-5a^3b+2a^3+18a^2b+12ab^2-2b^3-15ab-10a+10b\bigr)$\\
$(2,2)$ & $\frac1{720}ab\bigl(15a^3b-10a^2b^2+15ab^3-6a^3-30a^2b+90ab^2-6b^3$\\
 & $\qquad\quad{}+76a^2-15ab-44b^2-186a+54b+92\bigr)$\\
$(1,3)$ & $\frac1{240}ab\bigl(5ab^3-5a^3b+2a^3+6a^2b+24ab^2-2b^3$\\
 & $\qquad\quad{}+12a^2+45ab-12b^2-82a-38b+60\bigr)$\\
\bottomrule
\end{tabular}
\caption{Moments of the words with $a$ letters $1$ and $b$ letters $2$, where $\mu=ab/2$.}
\label{tab:two}
\end{table}

\subsection{The idea of the proof}

If we delete the last letter of a word, the changes of both statistics are easy to describe. This gives a recurrence for the moments,
which is also the starting point of \cite{BZ} and \cite{Thiel}. It contains the factor $1/N$, and this is where denominators can come from.
We center all words in $S(a)$ at $\mu(a)$, although for the words in $S(a,i)$ the mean is $\mu_i(a)$. With this choice the coefficients of the
recurrence do not depend on the last but one letter as soon as $N=0$, see \eqref{eq:key}. It follows that a polynomial that has to be divided by
$N$ is $0$ on the hyperplane $N=0$, and so the quotient is a polynomial.

\section{A common center}\label{sec:centre}

We fix $d$ and use the linear polynomials
\[
  N=\sum_ka_k,\qquad L_i=\sum_{k<i}a_k,\qquad R_i=\sum_{k>i}a_k,\qquad D_i=\tfrac12(R_i-L_i)
\]
in the variables $a_1,\dots,a_d$. Since $\mu(a)-\mu(a-\ee_i)=\frac12(N-a_i)=\frac12(L_i+R_i)$, the formulas \eqref{eq:means} give
\begin{equation}\label{eq:shift}
  \mu_i(a)=\mu(a)+D_i(a).
\end{equation}
For $a_i\ge1$ let $M_i^{r,s}(a)$ be the mean of $\ff{(\inv-\mu(a))}{r}\,\ff{(\maj-\mu(a))}{s}$ on $S(a,i)$. By \eqref{eq:shift} and the identity
$\ff{(x+y)}{r}=\sum_k\binom rk\ff xk\,\ff y{r-k}$ of Vandermonde we have
\begin{equation}\label{eq:FMM}
  \FM(a,i,r,s)=\sum_{k=0}^r\sum_{l=0}^s\binom rk\binom sl\,\ff{(-D_i(a))}{r-k}\,\ff{(-D_i(a))}{s-l}\,M_i^{k,l}(a).
\end{equation}
So it is enough to study the $M_i^{r,s}$. We put them into the power series
\[
  G_i(a)=\sum_{r,s\ge0}M_i^{r,s}(a)\frac{P^rQ^s}{r!\,s!}=\EE\bigl((1+P)^{\inv-\mu(a)}(1+Q)^{\maj-\mu(a)}\bigr)\qquad\text{on }S(a,i).
\]

Let $N\ge1$. Every word in $S(a+\ee_i,i)$ is a word $w\in S(a)$ followed by the letter $i$. If $j$ is the last letter of $w$, then
$\inv(wi)=\inv(w)+R_i(a)$, and $\maj(wi)$ is $\maj(w)+N$ if $j>i$ and $\maj(w)$ otherwise. The center changes by
$\mu(a+\ee_i)-\mu(a)=\frac12(N-a_i)$. The last letter of a random word in $S(a)$ is $j$ with probability $a_j/N$, and if it is $j$, then the word
is a random word in $S(a,j)$. Hence
\begin{equation}\label{eq:rec}
  N\,G_i(a+\ee_i)=\sum_{j=1}^da_jW_{ij}(a)G_j(a),\qquad W_{ij}(a)=(1+P)^{D_i(a)}(1+Q)^{B_{ij}(a)},
\end{equation}
where the terms with $a_j=0$ are $0$, $D_i=R_i-\frac12(N-a_i)$ as above, and
\begin{equation}\label{eq:B}
  B_{ij}=\begin{cases}N-\frac12(N-a_i)&\text{if }j>i,\\-\frac12(N-a_i)&\text{if }j\le i.\end{cases}
\end{equation}
The coefficient of $P^kQ^l$ in $W_{ij}(a)$ is $\binom{D_i}k\binom{B_{ij}}l$, a polynomial in $a_1,\dots,a_d$ of degree at most $k+l$. It is $1$ for
$k=l=0$, and otherwise its constant term is $0$. The proof rests on the following simple observation:
\begin{equation}\label{eq:key}
  \text{on the hyperplane $N=0$ the exponents $D_i$ and $B_{ij}=\tfrac12a_i$ do not depend on $j$.}
\end{equation}
If we centered the words with the last letter $j$ at $\mu_j(a)$, both exponents would contain the additional summand $D_j(a)$, and this would
not be true.

\section{The polynomials}\label{sec:poly}

For a polynomial $h\in\QQ[a_1,\dots,a_d]$ let
\[
  (Th)(a)=N\,h(a)-\sum_{j=1}^da_j\,h(a-\ee_j).
\]

\begin{lemma}\label{lem:T}
If $h$ is homogeneous of degree $m\ge1$, then $Th-mh$ is a sum of homogeneous polynomials of degrees $1,\dots,m-1$. For every polynomial $R$ with
$R(0)=0$ there is exactly one polynomial $h$ with $h(0)=0$ and $Th=R$. If $R\neq0$ has the degree $m$, then so has $h$, and the component of degree
$m$ of $R$ is $m$ times the component of degree $m$ of $h$.
\end{lemma}

\begin{proof}
By Taylor's formula $Th=\sum_ja_j(h(a)-h(a-\ee_j))$ is the sum of the polynomials $\frac{(-1)^{k+1}}{k!}\sum_ja_j\,\partial^kh/\partial a_j^k$ for
$k=1,\dots,m$. The first one is $mh$ by Euler's formula, and the $k$-th one is homogeneous of degree $m-k+1$. This is the first statement. So $T$ maps
the space of the polynomials of degree at most $m$ without constant term to itself, and it is triangular with respect to the degree, with the numbers
$1,\dots,m$ on the diagonal. The other statements follow.
\end{proof}

\begin{proposition}\label{prop:poly}
There are polynomials $f_1^{r,s},\dots,f_d^{r,s}$ and $h^{r,s}$ in $\QQ[a_1,\dots,a_d]$ for all $r,s\ge0$ such that the power series
$f_i=\sum_{r,s}f_i^{r,s}P^rQ^s/(r!\,s!)$ satisfy
\begin{enumerate}
\item[(i)] $\sum_ja_jf_j^{r,s}(a)=N\,h^{r,s}(a)$,
\item[(ii)] $N\,f_i(a+\ee_i)=\sum_ja_jW_{ij}(a)f_j(a)$ for all $i$, as an identity between power series in $P$ and $Q$ whose coefficients are
polynomials,
\item[(iii)] $f_i^{0,0}=h^{0,0}=1$, and $f_i^{r,s}(\ee_i)=h^{r,s}(0)=0$ if $(r,s)\ne(0,0)$.
\end{enumerate}
Moreover $M_i^{r,s}(a)=f_i^{r,s}(a)$ for all vectors $a$ of nonnegative integers with $a_i\ge1$, and $h^{r,s}(a)$ is the mean of
$\ff{(\inv-\mu(a))}{r}\,\ff{(\maj-\mu(a))}{s}$ on $S(a)$ for all vectors $a$ of nonnegative integers.
\end{proposition}

\begin{proof}
We construct the polynomials by induction on $r+s$. For $r+s=0$ we take $f_i^{0,0}=h^{0,0}=1$, and (i) and the coefficient of $P^0Q^0$ in (ii) are clear.
Now let $r+s\ge1$, and suppose that we have the polynomials for all pairs with a smaller sum. Multiply the coefficient of $P^rQ^s$ on the right side of
(ii) by $r!\,s!$, and let $g_i$ be the part of it that does not contain the unknown polynomials $f_j^{r,s}$. Thus
\begin{equation}\label{eq:g}
  g_i=\sum_{(k,l)\ne(0,0)}\ff rk\,\ff sl\sum_{j=1}^da_j\binom{D_i}k\binom{B_{ij}}l\,f_j^{r-k,s-l},
\end{equation}
where $0\le k\le r$ and $0\le l\le s$. On the hyperplane $N=0$ the binomial coefficients do not depend on $j$, by \eqref{eq:key}, and
$\sum_ja_jf_j^{r-k,s-l}=N\,h^{r-k,s-l}=0$ by (i). So $g_i$ is $0$ on this hyperplane, and hence
\begin{equation}\label{eq:u}
  g_i=N\,u_i
\end{equation}
with a polynomial $u_i$. Every summand of \eqref{eq:g} contains the factor $a_j$ and a product of binomial coefficients without constant term. So $g_i$ has
no terms of degree less than $2$, and $u_i(0)=0$. Let
\[
  R(a)=\sum_{j=1}^da_j\,u_j(a-\ee_j).
\]
Then $R(0)=0$. Let $h^{r,s}$ be the polynomial with $h^{r,s}(0)=0$ and $Th^{r,s}=R$ from Lemma~\ref{lem:T}, and let
\begin{equation}\label{eq:f}
  f_i^{r,s}(a)=h^{r,s}(a-\ee_i)+u_i(a-\ee_i)\qquad(i=1,\dots,d).
\end{equation}
Now $\sum_ja_jf_j^{r,s}(a)=\sum_ja_jh^{r,s}(a-\ee_j)+R(a)=N\,h^{r,s}(a)-(Th^{r,s})(a)+R(a)=N\,h^{r,s}(a)$, which is (i). Therefore
\[
  N\,f_i^{r,s}(a+\ee_i)=N\,h^{r,s}(a)+N\,u_i(a)=\sum_ja_jf_j^{r,s}(a)+g_i(a),
\]
and this is the coefficient of $P^rQ^s$ in (ii), multiplied by $r!\,s!$. Finally $f_i^{r,s}(\ee_i)=h^{r,s}(0)+u_i(0)=0$.

We prove $M_i^{r,s}(a)=f_i^{r,s}(a)$ by induction on $N$. If $N=1$, then $a=\ee_i$, and $S(a,i)$ contains only the word $i$. For it $\inv=\maj=\mu(a)=0$, so
$M_i^{r,s}(a)$ is $1$ for $r=s=0$ and $0$ otherwise, in agreement with (iii). If the equation is true for all vectors with the sum $N\ge1$, then
\eqref{eq:rec} and (ii) show that it is true for all vectors with the sum $N+1$. The mean over $S(a)$ is $\sum_j(a_j/N)M_j^{r,s}(a)=h^{r,s}(a)$ for $N\ge1$
by (i). For $N=0$ there is only the empty word, and the last statement follows from (iii).
\end{proof}

With \eqref{eq:FMM} this shows that the moments in Theorem~\ref{thm:main} are polynomials. For ordinary powers we use that $x^r$ is a linear combination of
$\ff x0,\dots,\ff xr$ in which $\ff xr$ has the coefficient $1$.

\subsection*{An example}
Let us compute the covariance. For $(r,s)=(1,0)$ and $(0,1)$ we have $g_i=\sum_ja_jD_i=ND_i$ and
\begin{equation}\label{eq:sumB}
  g_i=\sum_ja_jB_{ij}=NR_i-\tfrac12N(N-a_i)=ND_i .
\end{equation}
So $u_i=D_i$ in both cases. This does not depend on $a_i$, and therefore $R=\sum_ja_jD_j$, which is $0$ because
\begin{equation}\label{eq:zero}
  \sum_ja_jD_j=\tfrac12\sum_{j<k}(a_ja_k-a_ka_j)=0 .
\end{equation}
Thus $h^{1,0}=h^{0,1}=0$ and $f_i^{1,0}=f_i^{0,1}=D_i$, as it has to be by \eqref{eq:shift}. For $(r,s)=(1,1)$ we get
$g_i=\sum_ja_j(D_iD_j+B_{ij}D_j+D_iB_{ij})$, and by \eqref{eq:zero} and \eqref{eq:sumB} this is $N\sum_{j>i}a_jD_j+ND_i^2$. Hence
$u_i=D_i^2+\sum_{j>i}a_jD_j$. If $a_i$ decreases by $1$, then $D_j$ increases by $\frac12$ for $j>i$. So
\[
  R=\sum_ia_iD_i^2+\sum_{i<j}a_ia_j\bigl(D_j+\tfrac12\bigr)=\tfrac14\sum_{i<j}a_ia_j(a_j-a_i)+\tfrac12\sum_{i<j}a_ia_j ,
\]
where the last step is explained after \eqref{eq:LR} below. One checks easily that $T$ multiplies the first sum by $3$ and the second one by $2$. This gives
$h^{1,1}=\frac1{12}\sum_{i<j}a_ia_j(a_j-a_i)+\frac14\sum_{i<j}a_ia_j$, the first formula in \eqref{eq:cov}.

\section{The degree and the terms of highest degree}\label{sec:degree}

We keep the notation of Section~\ref{sec:poly} and write $c^{r,s}$ for the homogeneous component of degree $3(r+s)/2$ of $h^{r,s}$ if $r+s$ is even. If $r$ or
$s$ is negative, let $c^{r,s}=0$.

\begin{lemma}\label{lem:degree}
Let $t=r+s$. The polynomials $h^{r,s}$ and $f_i^{r,s}$ have degree at most $3t/2$. If $t$ is even, then $f_i^{r,s}-h^{r,s}$ has degree at most $3t/2-1$. If $t$ is
odd, then the component of degree $(3t-1)/2$ of $f_i^{r,s}$ is $\eta+D_iq$, where $\eta$ is the component of this degree of $h^{r,s}$ and
$q=r\,c^{r-1,s}+s\,c^{r,s-1}$.
\end{lemma}

\begin{proof}
We use induction on $t$. The case $t=0$ is clear. For $t\ge1$ the summands of \eqref{eq:g} for a pair $(k,l)$ have degree at most
\begin{equation}\label{eq:deg}
  1+(k+l)+\tfrac32(t-k-l)=\tfrac32t+1-\tfrac12(k+l).
\end{equation}

Let $t$ be odd. The summands with $k+l\ge2$ have degree at most $\frac32t$, and since this is not an integer, at most $\frac32t-\frac12$. The summands with
$k+l=1$ have degree at most $\frac32t+\frac12$. Because $t-1$ is even, the components of degree $\frac32(t-1)$ of $f_j^{r-1,s}$ and $f_j^{r,s-1}$ are $c^{r-1,s}$ and
$c^{r,s-1}$ for all $j$. So by \eqref{eq:sumB} the component of degree $\frac32t+\frac12$ of $g_i$ is
\[
  r\sum_ja_jD_ic^{r-1,s}+s\sum_ja_jB_{ij}c^{r,s-1}=ND_iq .
\]
Hence $u_i$ has degree at most $\frac32t-\frac12$, and its component of this degree is $D_iq$. The component of degree $\frac32t+\frac12$ of
$R=\sum_ja_ju_j(a-\ee_j)$ is $q\sum_ja_jD_j=0$, by \eqref{eq:zero}. So $R$ has degree at most $\frac32t-\frac12$, the same is true for $h^{r,s}$ by
Lemma~\ref{lem:T}, and \eqref{eq:f} gives the statements about $f_i^{r,s}$.

Let $t$ be even. The summands with $k+l=1$ contain polynomials $f_j^{r-1,s}$ or $f_j^{r,s-1}$ of degree at most $\frac32(t-1)-\frac12=\frac32t-2$. So they have
degree at most $\frac32t$, and by \eqref{eq:deg} this is true for all summands. Hence $u_i$ has degree at most $\frac32t-1$, $R$ and $h^{r,s}$ have degree at
most $\frac32t$, and \eqref{eq:f} gives the statements about $f_i^{r,s}$.
\end{proof}

\begin{proposition}\label{prop:top}
Let
\begin{equation}\label{eq:VK}
  V=\frac1{12}\Bigl(\sum_{j<k}a_ja_k(a_j+a_k)+2\sum_{j<k<l}a_ja_ka_l\Bigr)\qquad\text{and}\qquad K=\frac1{12}\sum_{j<k}a_ja_k(a_k-a_j).
\end{equation}
If $r+s$ is even, then
\begin{equation}\label{eq:top}
  (r+s)\,c^{r,s}=V\bigl(r(r-1)\,c^{r-2,s}+s(s-1)\,c^{r,s-2}\bigr)+2K\,rs\,c^{r-1,s-1}.
\end{equation}
Hence $c^{r,s}(a)=\EE(X^rY^s)$, where $X$ and $Y$ are jointly normal with mean $0$, variances $V(a)$ and covariance $K(a)$.
\end{proposition}

\begin{proof}
Let $t=r+s\ge2$ and $m=3t/2$. By Lemma~\ref{lem:T}, $m\,c^{r,s}$ is the component of degree $m$ of $R=\sum_ia_iu_i(a-\ee_i)$. Since $Nu_i=g_i$, the polynomial
$N\,m\,c^{r,s}$ is the component of degree $m+1$ of $\sum_ia_ig_i$. By \eqref{eq:deg} only the pairs with $k+l\le2$ contribute to it. With Lemma~\ref{lem:degree} we
get
\begin{align*}
  N\,m\,c^{r,s}={}&\sum_{i,j}a_ia_j\Bigl(\tfrac12r(r-1)D_i^2\,c^{r-2,s}+rs\,D_iB_{ij}\,c^{r-1,s-1}+\tfrac12s(s-1)B_{ij}^2\,c^{r,s-2}\Bigr)\\
  &+\sum_{i,j}a_ia_j\bigl(r\,D_i(\eta+D_jq)+s\,B_{ij}(\eta'+D_jq')\bigr),
\end{align*}
where $\eta,q$ and $\eta',q'$ belong to $(r-1,s)$ and $(r,s-1)$. Let $V_0=\sum_ia_iD_i^2$ and $\Lambda=\sum_ia_iL_iD_i$. By \eqref{eq:zero} and \eqref{eq:sumB},
\[
  \sum_ia_iD_i=0,\qquad\sum_{i,j}a_ia_jB_{ij}=0,\qquad\sum_{i,j}a_ia_jD_i^2=\sum_{i,j}a_ia_jD_iB_{ij}=NV_0 .
\]
The sum $\sum_ia_iB_{ij}$ is $NL_j$ plus a term that does not depend on $j$. So $\sum_{i,j}a_ia_jB_{ij}D_j=N\Lambda$, again by \eqref{eq:zero}. From \eqref{eq:B} we get
\[
  \sum_ja_jB_{ij}^2=N^2R_i-N(N-a_i)R_i+\tfrac14N(N-a_i)^2=N\bigl(a_iR_i+\tfrac14(L_i+R_i)^2\bigr).
\]
To compute the remaining sums we note that
\begin{equation}\label{eq:LR}
  \sum_ia_i^2R_i=\sigma,\qquad\sum_ia_iL_i^2=\sigma+2e,\qquad\sum_ia_iR_i^2=\sigma'+2e,\qquad\sum_ia_iL_iR_i=e,
\end{equation}
where $\sigma=\sum_{j<k}a_j^2a_k$, $\sigma'=\sum_{j<k}a_ja_k^2$ and $e=\sum_{j<k<l}a_ja_ka_l$. So $V_0=\frac14(\sigma+\sigma'+2e)$ and
$\Lambda=-\frac12(\sigma+e)$, and therefore
\[
  V_0+\Lambda=\tfrac14(\sigma'-\sigma)\qquad\text{and}\qquad\sum_{i,j}a_ia_jB_{ij}^2=N\bigl(\sigma+\tfrac14(\sigma+\sigma'+6e)\bigr)=N(V_0-2\Lambda).
\]
(The first equation was used in the example of Section~\ref{sec:poly}.) We insert all this and $q'=r\,c^{r-1,s-1}+(s-1)\,c^{r,s-2}$, and divide by $N$. The two terms with
$s(s-1)\Lambda\,c^{r,s-2}$ cancel, and we obtain
\[
  \tfrac32(r+s)\,c^{r,s}=\tfrac12V_0\bigl(r(r-1)\,c^{r-2,s}+s(s-1)\,c^{r,s-2}\bigr)+rs\,(V_0+\Lambda)\,c^{r-1,s-1}.
\]
Since $V_0=3V$ and $V_0+\Lambda=3K$, this is \eqref{eq:top}.

The generating function $\sum_{r,s}\EE(X^rY^s)x^ry^s/(r!\,s!)$ of the normal moments is $\Phi=\exp(\frac12Vx^2+Kxy+\frac12Vy^2)$. We compare the coefficients in
$x\,\partial\Phi/\partial x+y\,\partial\Phi/\partial y=(Vx^2+2Kxy+Vy^2)\Phi$ and see that these moments satisfy \eqref{eq:top}, too. For $r=s=0$ both numbers are $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We know from Section~\ref{sec:poly} that the moments are polynomials. Lemma~\ref{lem:degree} gives the bound for the degree in (b). In \eqref{eq:FMM} the summand with
$(k,l)$ has degree at most $(r-k)+(s-l)+\frac32(k+l)$. This is at most $\frac32(r+s)$, and it is smaller if $(k,l)\ne(r,s)$. So (a) follows as well, and for even $r+s$ the
component of degree $\frac32(r+s)$ is $c^{r,s}$ in all cases. If we replace the falling factorials by powers, then only moments with a smaller $r+s$ are added, and the
same is true.

Let $r+s$ be even and $d\ge2$. For $a=(1,b,0,\dots,0)$ we have $V=b(b+1)/12$ and $K=b(b-1)/12$. For $b\to\infty$ the correlation $K/V$ tends to $1$, and so
$c^{r,s}(a)/V(a)^{(r+s)/2}$ tends to the moment of order $r+s$ of a normal variable with mean $0$ and variance $1$, which is positive. Hence $c^{r,s}\ne0$.
\end{proof}

Now we also get Thiel's theorem. Let $m$ be a fixed vector with at least two positive entries and $a=tm$. Then the mean of
$(\inv-\mu(a))^r(\maj-\mu(a))^s$ on $S(a)$, divided by $V(a)^{(r+s)/2}=t^{3(r+s)/2}\,V(m)^{(r+s)/2}$, converges for $t\to\infty$ to $c^{r,s}(m)/V(m)^{(r+s)/2}$ if $r+s$ is
even and to $0$ if $r+s$ is odd. (For $(r,s)=(2,0)$ this says that $V(a)$ is the main term of the variance.) These limits are the mixed moments of a pair of normal
variables with mean $0$, variance $1$ and correlation $K(m)/V(m)$. A normal distribution is
determined by its moments, so the convergence of the moments implies the convergence of the distributions. The same is true on the sets $S(a,i)$, by (a).

\section{All numbers of letters}\label{sec:quasi}

\begin{proof}[Proof of Proposition~\ref{prop:quasi}]
We fix $r$ and $s$. For $d\ge0$ let $p_d\in\QQ[a_1,\dots,a_d]$ be the polynomial whose values are the means on the left side of \eqref{eq:quasi}. If $a_k=0$, then the letter $k$
does not occur in the words of $S(a)$. If we rename the letters $k+1,\dots,d$ and call them $k,\dots,d-1$, the two statistics do not change. So $p_d$ with $a_k=0$ is the
polynomial $p_{d-1}$ in the other variables. Now let $1\le k_1<\dots<k_l\le d$, and set all variables except $a_{k_1},\dots,a_{k_l}$ to $0$. We see that the coefficient of
$a_{k_1}^{\alpha_1}\cdots a_{k_l}^{\alpha_l}$ in $p_d$, where all exponents are positive, is equal to the coefficient of $a_1^{\alpha_1}\cdots a_l^{\alpha_l}$ in $p_l$. We call this
number $c_\alpha$. By Theorem~\ref{thm:main} it is $0$ if $\alpha_1+\dots+\alpha_l>3(r+s)/2$.
\end{proof}

So one needs only finitely many numbers to know the moment of the order $(r,s)$ for all words. For $(1,1)$ they are $c_{(1,2)}=\frac1{12}$, $c_{(2,1)}=-\frac1{12}$ and
$c_{(1,1)}=\frac14$, and all other $c_\alpha$ are $0$.

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, use exact arithmetic and run for less than a minute each.

The program \file{verify.py} knows only the definitions. It lists all words with $2$, $3$ and $4$ letters up to the lengths $12$, $9$ and $8$, finds the
polynomials of Theorem~\ref{thm:main}(a) for $r+s\le4$ from the short words, and checks them for all longer words. It also checks \eqref{eq:means}, \eqref{eq:cov},
\eqref{eq:last}, both tables, and the moments for permutations of at most $8$ letters.

The program \file{second\_check.py} shares no code with the first one. It carries out the construction of Section~\ref{sec:poly} with exact polynomials, up to $r+s=6$ for two
letters, $4$ for three letters and $3$ for four letters. It checks Lemma~\ref{lem:degree}, \eqref{eq:top} and the statement on letters that do not occur in
Section~\ref{sec:quasi}, and compares the values with the moments of all words that contain each of two letters at most $9$ times or each of three letters at most $4$ times.

The second formula in \eqref{eq:cov} and the entries of Table~\ref{tab:two} for $r+s\ge3$ were found with \file{second\_check.py}. No other computation is used in the proofs.

\section{Questions}\label{sec:questions}

Thiel's proof of \cite[Lemma 1]{Thiel} divides the words into finitely many classes according to the letters in at most $4(r+s)$ places. Every class contributes a rational
function, and only the sum is a polynomial. Is there a combinatorial reason?

Is there a formula for the power series $\sum_{r,s}h^{r,s}P^rQ^s/(r!\,s!)$, or for the coefficients $c_\alpha$? For permutations the joint distribution of the two statistics has a
product formula due to Roselle, and Swanson \cite{Swanson} derived the theorem of Baxter and Zeilberger from it. Can one do the same for words?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}